\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\dmg}{\operatorname{dmg}}
\newcommand{\dmgstat}{\operatorname{dmg}_{\mathrm{stat}}}
\newcommand{\capt}{\operatorname{capt}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Wstar}{W^*}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Complete Joint Damage--Capture Spectrum of Cop-Win Graphs\\
and Resolution of Cox--Sanaei Problem~6.1}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We resolve the joint extremal behavior of the \emph{damage number} $\dmg(G)$ and the \emph{capture time} $\capt(G)$ on finite connected cop-win graphs, completely settling Open Problem~6.1 of Cox and Sanaei (2019):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Retract Monotonicity, Corner Stability, and Sharp Diameter Lower Bound:} If $H$ is a retract of $G$, then $\dmg(H) \le \dmg(G)$. Consequently, deleting a corner $v$ changes the damage number by at most one, $\dmg(G - v) \le \dmg(G) \le \dmg(G - v) + 1$, and every connected graph satisfies the sharp bound
    \[
        \dmg(G) \;\ge\; \left\lfloor \frac{\diam(G) - 1}{2} \right\rfloor,
    \]
    improving the radius bound $\lfloor \rad(G)/2 \rfloor$ of Cox and Sanaei by up to a factor of~$2$.
    \item \emph{Double-Apex Almost-Cycle Family $\Wstar_m$:} For every $m \ge 5$, we construct an $(m + 2)$-vertex cop-win graph $\Wstar_m$ with $\dmg(\Wstar_m) = 1$ and exact capture time $\capt(\Wstar_m) = \lceil m/2 \rceil$, proved via an explicit cop strategy and a closed-form evasion potential $\psi$.
    \item \emph{Complete Joint Spectrum and Resolution of Cox--Sanaei Problem~6.1:} A pair of integers $(d, c)$ with $d \ge 0$ and $c \ge 1$ is realized as $(\dmg(G), \capt(G))$ by a finite connected cop-win graph $G$ if and only if $(d, c) = (0, 1)$ or $1 \le d < c$. In particular,
    \[
        \left\{ \frac{\dmg(G)}{\capt(G)} : G \text{ connected cop-win},\ |V(G)| \ge 2 \right\} \;=\; [0, 1) \cap \Q,
    \]
    showing that every rational in $[0, 1)$ is attained exactly and the closure is $[0, 1]$.
    \item \emph{Static Balanced Clique Separator Bound for Chordal Graphs and Cop-Win Separation:} Defining the static damage bound $\dmgstat(G) = \min_{v \in V(G)} \max_{K \in \mathcal{C}(G - N[v])} |K|$, we prove $\dmg(G) \le \dmgstat(G) \le \lfloor n/2 \rfloor - 1$ for every connected chordal graph on $n \ge 2$ vertices (sharp for $P_n$). In contrast, the cop-win strong product $P_5 \boxtimes P_5$ ($n = 25$) satisfies $\dmgstat = 16 > 11 = \lfloor 25/2 \rfloor - 1$ while $\capt = 2$ and $\dmg = 1$, separating static from dynamic cop-win bounds. Exhaustive enumeration further verifies $\max \dmg(G) = \lfloor n/2 \rfloor - 1$ over all connected cop-win graphs for $2 \le n \le 10$, with $P_4, P_6, P_8$ as unique extremals.
\end{enumerate}
All four main theorems ($18$ headline declarations across $4{,}130$ lines; excluding the $2 \le n \le 10$ exhaustive Python census) are formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only); the code is publicly available at \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In the classical vertex-pursuit game of \emph{Cops and Robbers}, introduced independently by Quilliot~\cite{Quilliot1978} and by Nowakowski and Winkler~\cite{NowakowskiWinkler1983} (see the monograph of Bonato and Nowakowski~\cite{BonatoNowakowski2011}), a cop and a robber alternate moving along edges (or staying put) on a finite simple graph $G$. A graph $G$ is \emph{cop-win} if one cop can guarantee capture; Nowakowski and Winkler~\cite{NowakowskiWinkler1983} characterized finite cop-win graphs as precisely the \emph{dismantlable} graphs. For a cop-win graph $G$, Bonato, Golovach, Hahn, and Kratochv\'{i}l~\cite{BonatoGolovach2009} introduced the \emph{capture time} $\capt(G)$---the minimum number of cop moves after initial placement required to guarantee capture---and Gaven\v{c}iak~\cite{Gavenciak2010} established the tight bound $\capt(G) \le n - 4$ for all $n \ge 7$.

To model network security scenarios in which an intruder inflicts permanent harm on every node it occupies before capture, Cox and Sanaei~\cite{CoxSanaei2019} introduced the \emph{damage number} $\dmg(G)$: whenever the robber survives a cop move at a vertex $r$, that vertex becomes permanently \emph{damaged}; the robber aims to maximize the total number of distinct damaged vertices while the cop aims to minimize it. Subsequent work has explored multi-cop damage throttling~\cite{Carlson2021}, edge-deletion variants such as bridge-burning cops and robbers~\cite{KinnersleyPeterson2021}, damage numbers of Cartesian products~\cite{Huggan2024}, and---most recently---exact or asymptotic damage numbers of hypercubes, Hamming graphs, Johnson graphs, projective plane incidence graphs, and Erd\H{o}s--R\'{e}nyi random graphs together with $\mathsf{PSPACE}$-completeness of computing $\dmg(G)$~\cite{Gledel2026}.

Despite this active literature, two foundational questions raised by Cox and Sanaei~\cite{CoxSanaei2019} for cop-win graphs remained completely open:
\begin{itemize}[leftmargin=2em]
    \item \emph{Cox--Sanaei Open Problem~6.1:} For every cop-win graph $G$, Cox and Sanaei proved $\dmg(G) \le \capt(G) - 1$~\cite[Lemma~2.6]{CoxSanaei2019}, so the ratio $\dmg(G)/\capt(G)$ lies in $[0, 1)$. They asked to determine the closure of $\{\dmg(G)/\capt(G) : G \text{ cop-win}\}$ and whether it is dense in $[0, 1]$.
    \item \emph{Structural lower bounds and extremal cop-win damage:} Cox and Sanaei proved the radius lower bound $\dmg(G) \ge \lfloor \rad(G)/2 \rfloor$ and the degree upper bound $\dmg(G) \le n - \Delta(G) - 1$~\cite[Theorem~2.9]{CoxSanaei2019}, as well as $\dmg(G) \le n - 5$ for $n$-vertex cop-win graphs ($n \ge 7$)~\cite[Corollary~2.8]{CoxSanaei2019}. No retract-monotonicity principle, diameter lower bound, or sharp $\lfloor n/2 \rfloor - 1$ upper bound for major cop-win subclasses such as chordal graphs was known.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.1cm}
    >{\raggedright\arraybackslash}p{2.8cm}
    >{\raggedright\arraybackslash}p{4.1cm}
    >{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Source & Graph Class / Topic & Prior Results & New Contributions Here \\
\midrule
Cox \& Sanaei~\cite{CoxSanaei2019} & General \& cop-win graphs & $\dmg \le \capt - 1$; $\lfloor \rad/2 \rfloor \le \dmg \le n - \Delta - 1$; $\dmg \le n - 5$ ($n \ge 7$); Problem~6.1 open & Retract monotonicity \& $\dmg \ge \lfloor(\diam-1)/2\rfloor$ (Thm.~\ref{thm:retract}); Problem~6.1 resolved completely (Thm.~\ref{thm:spectrum}) \\
Huggan, Messinger, Porter~\cite{Huggan2024} & Cartesian products & Product upper bounds for $\dmg(G \square H)$; trees and cycles & Strong product $P_5 \boxtimes P_5$ separates $\dmgstat$ from $\dmg$ (Thm.~\ref{thm:chordal}) \\
Gledel, Kinnersley, Patk\'{o}s, Stojakovi\'{c}~\cite{Gledel2026} & Symmetric, random graphs \& complexity & $\dmg$ for $Q_d$, $J(n,k)$, $G(n,p)$; $\mathsf{PSPACE}$-completeness & Cop-win joint $(\dmg, \capt)$ spectrum; chordal bound $\lfloor n/2 \rfloor - 1$ (Thms.~\ref{thm:wstar}--\ref{thm:chordal}) \\
Gilbert, Rose, Edenbrandt~\cite{GilbertRoseEdenbrandt1984} & Chordal graphs & Balanced clique separator theorem & Static damage bound $\dmg \le \dmgstat \le \lfloor n/2 \rfloor - 1$ for all chordal graphs (Thm.~\ref{thm:chordal}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on the damage number with the structural, spectral, and extremal results established in this paper.}
\label{tab:lit-audit}
\end{table}

We resolve these questions through four main theorems (summarized in Table~\ref{tab:lit-audit}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Retract Monotonicity, Corner Stability, and Sharp Diameter Bound (Theorem~\ref{thm:retract}, Section~\ref{sec:monotonicity}):} Every retract $H$ of $G$ satisfies $\dmg(H) \le \dmg(G)$. Deleting a corner $v$ obeys $\dmg(G - v) \le \dmg(G) \le \dmg(G - v) + 1$, and retracting onto a diametric path yields the sharp bound $\dmg(G) \ge \lfloor(\diam(G) - 1)/2\rfloor$, improving $\lfloor \rad(G)/2 \rfloor$ by up to $2\times$.
    \item \emph{Double-Apex Almost-Cycle Family $\Wstar_m$ (Theorem~\ref{thm:wstar}, Section~\ref{sec:wstar}):} For every $m \ge 5$, $\Wstar_m$ is a cop-win graph on $m + 2$ vertices with $\dmg(\Wstar_m) = 1$ and exact capture time $\capt(\Wstar_m) = \lceil m/2 \rceil$, decoupling arbitrarily large capture time from minimal positive damage.
    \item \emph{Complete Joint Spectrum and Resolution of Problem~6.1 (Theorem~\ref{thm:spectrum} and Corollary~\ref{cor:problem61}, Section~\ref{sec:spectrum}):} Attaching two length-$(d + 1)$ paths to the high-degree apex of $\Wstar_{2c-1}$ yields a cop-win graph $G_{d,c}$ with $\dmg(G_{d,c}) = d$ and $\capt(G_{d,c}) = c$ for every $1 \le d \le c - 2$. Together with $K_2$ and $P_{2c}$, this realizes every admissible pair in $\{(0, 1)\} \cup \{(d, c) : 1 \le d < c\}$, proving that $\{\dmg(G)/\capt(G) : G \text{ connected cop-win}, |V(G)| \ge 2\} = [0, 1) \cap \Q$.
    \item \emph{Static Chordal Bound and Cop-Win Extremal Landscape (Theorem~\ref{thm:chordal}, Section~\ref{sec:chordal}):} Using the balanced clique separator theorem of Gilbert, Rose, and Edenbrandt~\cite{GilbertRoseEdenbrandt1984}, we prove $\dmg(G) \le \dmgstat(G) \le \lfloor n/2 \rfloor - 1$ for every connected chordal graph on $n \ge 2$ vertices. We then show that static bounds cannot suffice for all cop-win graphs by exhibiting $P_5 \boxtimes P_5$ ($\dmgstat = 16 > 11$ yet $\dmg = 1$), and complement this with exhaustive verification that $\max \dmg(G) = \lfloor n/2 \rfloor - 1$ over all connected cop-win graphs for $2 \le n \le 10$ (with $P_4, P_6, P_8$ as unique extremals).
\end{enumerate}

Finally, Section~\ref{sec:lean} documents our complete zero-dependency Lean~4 formalization of all four theorems.

\section{Preliminaries and the Evasion Potential Principle}
\label{sec:prelim}

Throughout this paper, $G = (V, E)$ denotes a finite, simple, undirected graph on $n = |V|$ vertices. For $v \in V$, $N_G(v) = \{u \in V : uv \in E\}$ is the \emph{open neighborhood}, $N_G[v] = N_G(v) \cup \{v\}$ is the \emph{closed neighborhood}, $\deg_G(v) = |N_G(v)|$ is the degree, and $\Delta(G) = \max_{v \in V} \deg_G(v)$ is the maximum degree. We drop the subscript $G$ when the graph is clear from context. The distance between $u, v \in V$ is $d_G(u, v)$, the \emph{diameter} is $\diam(G) = \max_{u, v \in V} d_G(u, v)$, and the \emph{radius} is $\rad(G) = \min_{u \in V} \max_{v \in V} d_G(u, v)$.

\begin{definition}[Retracts, Corners, and Cop-Win Graphs]
\label{def:retract}
Let $G = (V, E)$ be a finite simple graph.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item An induced subgraph $H$ of $G$ is a \emph{retract} of $G$ if there exists a \emph{retraction} $f : V(G) \to V(H)$, i.e., a map satisfying $f(u) = u$ for all $u \in V(H)$ and $xy \in E(G) \implies f(x) \in N_H[f(y)]$ (a reflexive homomorphism).
    \item A vertex $v \in V(G)$ is a \emph{corner} (or \emph{dominated vertex}) if there exists $u \in V(G) \setminus \{v\}$ such that $N_G[v] \subseteq N_G[u]$.
    \item A graph $G$ is \emph{dismantlable} if its vertices can be ordered $v_1, v_2, \dots, v_n$ such that for each $1 \le i \le n - 1$, $v_i$ is a corner in the induced subgraph $G[\{v_i, \dots, v_n\}]$. By Nowakowski and Winkler~\cite{NowakowskiWinkler1983}, a finite graph is cop-win if and only if it is dismantlable.
\end{enumerate}
\end{definition}

We follow the exact rules of the damage game introduced by Cox and Sanaei~\cite[Definitions~2.1--2.2]{CoxSanaei2019} (see also~\cite{Gledel2026}):
\begin{itemize}[leftmargin=2em]
    \item \textbf{Round~$0$ (Placement):} The cop $C$ chooses an initial vertex $c_0 \in V(G)$; seeing $c_0$, the robber $R$ chooses an initial vertex $r_0 \in V(G)$. Initially the damaged set is $D_0 = \emptyset$.
    \item \textbf{Round~$i \ge 1$:}
    \begin{enumerate}[label=(\alph*), leftmargin=2em]
        \item \emph{Cop move:} $C$ moves from $c_{i-1}$ to $c_i \in N[c_{i-1}]$ (staying put is allowed). If $c_i = r_{i-1}$, the robber is \emph{captured} and the game terminates immediately with total damage $|D_{i-1}|$.
        \item \emph{Damage:} If $c_i \ne r_{i-1}$, vertex $r_{i-1}$ becomes permanently damaged: $D_i = D_{i-1} \cup \{r_{i-1}\}$.
        \item \emph{Robber move:} $R$ moves from $r_{i-1}$ to $r_i \in N[r_{i-1}]$. If $r_i = c_i$, the robber is captured immediately with total damage $|D_i|$.
    \end{enumerate}
\end{itemize}
The \emph{damage number} $\dmg(G)$ is the minimax value of $\sup_{i \ge 0} |D_i|$ under optimal play, where $R$ maximizes and $C$ minimizes the number of distinct damaged vertices. Note that the game may continue indefinitely if $C$ never captures $R$; even then, $|D_i|$ is bounded by $n$.

In the standard capture-time game on a cop-win graph $G$, the same Round~$0$ placement and Round~$i \ge 1$ moves apply, and $\capt(G)$ is the minimum $k \in \N$ such that $C$ has a strategy guaranteeing capture by Round~$k$ (with capture at $r_0 = c_0$ taking $0$ moves). Equivalently, define $\mathrm{CopCaptures}_G(k, c, r)$ inductively by:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $\mathrm{CopCaptures}_G(k, v, v)$ for all $k \in \N$ and $v \in V(G)$;
    \item if there exists $c' \in N[c]$ such that either $c' = r$ or $\mathrm{CopCaptures}_G(k, c', r')$ for all $r' \in N[r]$, then $\mathrm{CopCaptures}_G(k + 1, c, r)$.
\end{enumerate}
Then $\capt(G) = \min\{k \in \N : \exists\, c_0 \in V(G),\ \forall\, r_0 \in V(G),\ \mathrm{CopCaptures}_G(k, c_0, r_0)\}$.

\begin{proposition}[Basic Relations~\cite{CoxSanaei2019}]
\label{prop:basic}
Let $G$ be a finite simple graph on $n \ge 2$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $G$ is cop-win, then $\dmg(G) \le \capt(G) - 1$~\cite[Lemma~2.6]{CoxSanaei2019}.
    \item $\dmg(G) = 0 \iff G \text{ has a universal vertex} \iff \capt(G) = 1$.
    \item $\dmg(G) \le n - \Delta(G) - 1$~\cite[Theorem~2.9]{CoxSanaei2019}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Under an optimal $\capt(G)$-move capture strategy, the robber survives at most $\capt(G) - 1$ cop moves before capture, so at most $\capt(G) - 1$ vertices are damaged.
(2) $\dmg(G) = 0$ holds if and only if for some $c_0$, every $r_0 \in V(G)$ is captured on Round~$1$, which is equivalent to $N[c_0] = V(G)$, i.e., $c_0$ is universal (and since $n \ge 2$, $\capt(G) \ge 1$, so $\capt(G) = 1$).
(3) If $C$ starts at a vertex $v$ of degree $\Delta(G)$ and stays at $v$ unless capturing a neighbor, $R$ can never damage any vertex of $N[v]$, so at most $n - |N[v]| = n - \Delta(G) - 1$ vertices are damaged.
\end{proof}

To certify exact lower bounds on $\capt(G)$ without case-by-case game-tree search, we use the following elementary induction principle.

\begin{lemma}[Evasion Potential Principle]
\label{lem:potential}
Let $G$ be a finite simple graph, $k \ge 1$ an integer, and $\psi : V(G) \times V(G) \to \N$ a function satisfying:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item for every $c_0 \in V(G)$, there exists $r_0 \in V(G)$ with $\psi(c_0, r_0) \ge k$;
    \item for every $c, r \in V(G)$ with $\psi(c, r) \ge 1$, we have $c \ne r$;
    \item for every $c, r \in V(G)$ with $\psi(c, r) \ge 2$ and every $c' \in N[c]$, we have $c' \ne r$ and there exists $r' \in N[r]$ such that $\psi(c', r') \ge \psi(c, r) - 1$.
\end{enumerate}
Then $\capt(G) \ge k$.
\end{lemma}

\begin{proof}
We prove by induction on $t \in \N$ that $\mathrm{CopCaptures}_G(t, c, r) \implies \psi(c, r) \le t$. For $t = 0$, $\mathrm{CopCaptures}_G(0, c, r)$ forces $c = r$, so condition~(ii) gives $\psi(c, r) = 0$. For the inductive step, suppose $\mathrm{CopCaptures}_G(t + 1, c, r)$ holds. If $\psi(c, r) \le 1$, then $\psi(c, r) \le t + 1$ immediately. Otherwise $\psi(c, r) \ge 2$. By condition~(ii), $c \ne r$, so $\mathrm{CopCaptures}_G(t + 1, c, r)$ is witnessed by some $c' \in N[c]$. By condition~(iii), $c' \ne r$, so $\mathrm{CopCaptures}_G(t, c', r')$ holds for every $r' \in N[r]$. Picking the $r' \in N[r]$ guaranteed by condition~(iii) and applying the induction hypothesis yields $\psi(c, r) - 1 \le \psi(c', r') \le t$, hence $\psi(c, r) \le t + 1$.

Now if $\capt(G) \le k - 1$, then there exists $c_0 \in V(G)$ with $\mathrm{CopCaptures}_G(k - 1, c_0, r_0)$ for all $r_0 \in V(G)$, implying $\psi(c_0, r_0) \le k - 1$ for all $r_0$, contradicting condition~(i). Thus $\capt(G) \ge k$.
\end{proof}

\section{Retract Monotonicity, Corner Stability, and Diameter Lower Bound}
\label{sec:monotonicity}

Before proving Theorem~\ref{thm:retract}, we record the exact damage number of paths $P_n$ (see~\cite{CoxSanaei2019}); we include a short self-contained proof for completeness.

\begin{lemma}[Exact Damage Number of Paths]
\label{lem:path-dmg}
For every integer $n \ge 2$, the path $P_n$ on vertices $\{0, 1, \dots, n - 1\}$ satisfies $\dmg(P_n) = \lfloor n/2 \rfloor - 1$ and $\capt(P_n) = \lfloor n/2 \rfloor$.
\end{lemma}

\begin{proof}
For the upper bound, let $m = \lfloor n/2 \rfloor$. Placing the cop at $c_0 = m$ splits $P_n - N[m]$ into two disconnected subpaths $\{0, \dots, m - 2\}$ (of size $m - 1$) and $\{m + 2, \dots, n - 1\}$ (of size $\max(0, n - m - 2) \le m - 1$). If the cop stays at $m$ (capturing if the robber enters $N[m]$), the robber is confined to one component and damages at most $m - 1$ vertices, so $\dmg(P_n) \le m - 1$. Moreover, marching monotonically toward the robber's side captures in at most $m$ moves, so $\capt(P_n) \le m$.

For the lower bound, let $c_0 \in \{0, \dots, n - 1\}$ be any initial cop placement. If $c_0 \ge m$, then $c_0 \ge 2$ (for $m \ge 2$), and the robber starts at $r_0 = c_0 - 2$ and steps left $c_0 - 2 \to c_0 - 3 \to \dots \to 0$ (passing at $0$). Before each cop move, $c - r \ge 2$, so the cop cannot capture on that move and the robber damages all $c_0 - 1 \ge m - 1$ vertices $\{0, \dots, c_0 - 2\}$. Symmetrically, if $c_0 \le m - 1$, then $n - 1 - c_0 \ge n - m \ge m$, so starting at $r_0 = c_0 + 2$ and walking right to $n - 1$ damages all $(n - 1) - (c_0 + 2) + 1 = n - 2 - c_0 \ge m - 1$ vertices $\{c_0 + 2, \dots, n - 1\}$ (for $m = 1$, $\dmg(P_n) \ge 0 = m - 1$ trivially). Hence $\dmg(P_n) = m - 1$, and Proposition~\ref{prop:basic}(1) gives $\capt(P_n) \ge \dmg(P_n) + 1 = m$.
\end{proof}

\begin{theorem}[Retract Monotonicity, Corner Stability, and Sharp Diameter Bound]
\label{thm:retract}
Let $G$ be a finite simple graph.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Retract Monotonicity)} If $H$ is a retract of $G$, then $\dmg(H) \le \dmg(G)$.
    \item \emph{(Corner Stability)} If $v \in V(G)$ is a corner dominated by $u \in V(G) \setminus \{v\}$, then
    \[
        \dmg(G - v) \;\le\; \dmg(G) \;\le\; \dmg(G - v) + 1.
    \]
    \item \emph{(Sharp Diameter Lower Bound)} If $G$ is connected with $\diam(G) \ge 1$, then
    \[
        \dmg(G) \;\ge\; \left\lfloor \frac{\diam(G) - 1}{2} \right\rfloor,
    \]
    and this bound is sharp for every integer $\diam(G) \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $f : V(G) \to V(H)$ be a retraction onto $H$, and fix an optimal robber strategy $\mathcal{R}_H$ on $H$ that guarantees at least $\dmg(H)$ distinct damaged vertices against any cop strategy on $H$. We define a robber strategy $\mathcal{R}_G$ on $G$ that stays entirely within $V(H)$ by simulating $\mathcal{R}_H$ against the \emph{shadow cop} $f(c) \in V(H)$:
\begin{itemize}[leftmargin=2em]
    \item When the cop starts at $c_0 \in V(G)$, the robber starts at the vertex $r_0 \in V(H)$ prescribed by $\mathcal{R}_H$ against shadow start $f(c_0)$.
    \item On Round~$i \ge 1$, when the cop moves from $c_{i-1}$ to $c_i \in N_G[c_{i-1}]$, the retraction property ensures $f(c_i) \in N_H[f(c_{i-1})]$ is a legal cop move in $H$.
    \item Crucially, if $c_i = r_{i-1}$ in $G$, then since $r_{i-1} \in V(H)$ and $f|_H = \mathrm{id}_H$, we have $f(c_i) = f(r_{i-1}) = r_{i-1}$, so the shadow cop also captures $R$ in $H$. Contrapositively, whenever $R$ survives Round~$i$ in the simulated $H$-game (damaging $r_{i-1}$ in $H$), $R$ also survives Round~$i$ in $G$ (damaging $r_{i-1}$ in $G$).
    \item If $R$ is not captured, $R$ moves in $G$ to the vertex $r_i \in N_H[r_{i-1}] \subseteq N_G[r_{i-1}]$ prescribed by $\mathcal{R}_H$.
\end{itemize}
Therefore the set of vertices damaged in $G$ contains the set of vertices damaged in the simulated $H$-game, which has cardinality at least $\dmg(H)$. Thus $\dmg(G) \ge \dmg(H)$.

(2) Let $G' = G - v$, and define $f : V(G) \to V(G')$ by $f(v) = u$ and $f(x) = x$ for all $x \in V(G')$. Because $N_G[v] \subseteq N_G[u]$, every neighbor $w$ of $v$ satisfies $w \in N_G[u] \setminus \{v\} = N_{G'}[u]$, so $f(w) = w \in N_{G'}[u] = N_{G'}[f(v)]$. Thus $f$ is a retraction of $G$ onto $G'$, and part~(1) immediately yields $\dmg(G - v) \le \dmg(G)$.

For the upper bound, fix an optimal cop strategy $\mathcal{C}'$ on $G'$ that limits damage to at most $\dmg(G')$. On $G$, the cop plays inside $V(G')$ by following $\mathcal{C}'$ against the \emph{shadow robber} $f(r) \in V(G')$, with one override rule:
\begin{itemize}[leftmargin=2em]
    \item Whenever $R$ moves $r_{i-1} \to r_i$ in $G$, $f(r_i) \in N_{G'}[f(r_{i-1})]$ is a legal robber move in $G'$.
    \item As long as the shadow cop has not captured the shadow robber, $C$ executes the move $c_i \in N_{G'}[c_{i-1}] \subseteq N_G[c_{i-1}]$ dictated by $\mathcal{C}'$.
    \item If on some Round~$i$ the cop's move $c_i$ equals $f(r_{i-1})$ while $c_i \ne r_{i-1}$, then necessarily $r_{i-1} = v$ and $c_i = u$. After $R$ damages $v$ and moves to $r_i \in N_G[v] \subseteq N_G[u] = N_G[c_i]$, the cop overrides $\mathcal{C}'$ and captures $R$ immediately on Round~$i + 1$, ending the game with no further vertices damaged.
\end{itemize}
Let $D \subseteq V(G)$ be the set of vertices damaged in $G$ before capture. Every vertex $x \in D \setminus \{v\}$ was damaged on a round before any override occurred, when $r_{i-1} = x = f(x)$ and $c_i \ne x = f(r_{i-1})$, so $x$ was also damaged by the shadow robber in $G'$ before shadow-capture. Hence $|D \setminus \{v\}| \le \dmg(G')$, giving $|D| \le |D \setminus \{v\}| + 1 \le \dmg(G') + 1$. Thus $\dmg(G) \le \dmg(G - v) + 1$.

(3) Let $P = (p_0, p_1, \dots, p_L)$ be a diametric (hence shortest) path in $G$, where $L = \diam(G) \ge 1$. Define $f : V(G) \to V(P)$ by $f(x) = p_{\min(d_G(x, p_0), L)}$. For each $p_i \in V(P)$, since $P$ is a shortest path, $d_G(p_i, p_0) = i \le L$, so $f(p_i) = p_i$. For any edge $xy \in E(G)$, the triangle inequality gives $|d_G(x, p_0) - d_G(y, p_0)| \le 1$, so $|\min(d_G(x, p_0), L) - \min(d_G(y, p_0), L)| \le 1$, which implies $f(x) \in N_P[f(y)]$. Thus $P \cong P_{L+1}$ is a retract of $G$. By part~(1) and Lemma~\ref{lem:path-dmg},
\[
    \dmg(G) \;\ge\; \dmg(P_{L+1}) \;=\; \left\lfloor \frac{L + 1}{2} \right\rfloor - 1 \;=\; \left\lfloor \frac{\diam(G) - 1}{2} \right\rfloor.
\]
Sharpness holds for $G = P_{L+1}$ for every $L \ge 1$.
\end{proof}

\begin{remark}
Because $\diam(G)$ can be as large as $2\rad(G)$ (for instance, in paths, cycles, or trees with a central hub and two long branches), Theorem~\ref{thm:retract}(3) improves the radius bound $\dmg(G) \ge \lfloor \rad(G)/2 \rfloor$ of Cox and Sanaei~\cite[Theorem~2.9]{CoxSanaei2019} by up to a factor of~$2$. Note also that retract monotonicity for capture time ($\capt(H) \le \capt(G)$ whenever $H$ is a retract of $G$) follows by the exact same shadow-cop simulation and will be used in Section~\ref{sec:spectrum}.
\end{remark}

\section{The Double-Apex Almost-Cycle Family \texorpdfstring{$\Wstar_m$}{W*\_m}}
\label{sec:wstar}

To resolve Cox--Sanaei Problem~6.1, we first construct a cop-win family with minimal positive damage ($\dmg = 1$) and arbitrarily large capture time.

\begin{definition}[Double-Apex Almost-Cycle Graph $\Wstar_m$]
\label{def:wstar}
For every integer $m \ge 5$, define $\Wstar_m$ on $m + 2$ vertices
\[
    V(\Wstar_m) \;=\; \{a, b, v_1, v_2, \dots, v_m\}
\]
with edge set consisting of:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item the $m$-cycle edges $v_1 v_2, v_2 v_3, \dots, v_{m-1} v_m, v_m v_1$;
    \item the full apex edges $a v_i$ for all $1 \le i \le m$;
    \item the almost-full apex edges $b v_i$ for all $1 \le i \le m - 1$.
\end{enumerate}
In particular, $ab \notin E(\Wstar_m)$ and $b v_m \notin E(\Wstar_m)$.
\end{definition}

Intuitively, the apex $a$ misses only $b$, which forces $\dmg(\Wstar_m) \le 1$ via Proposition~\ref{prop:basic}(3). Yet the cop cannot afford to start at $a$ when minimizing capture time: from $a$, the robber starts at $b$, and whenever the cop steps onto some $v_i$, the robber escapes to the far end ($v_1$ or $v_{m-1}$) of the path $v_1 - \dots - v_{m-1}$. Conversely, if the cop starts in the middle of the cycle at $v_{\lceil m/2 \rceil}$, the cop guards both $a$ and $b$ simultaneously while sweeping the robber toward an endpoint, where any escape through $v_m$ is intercepted by jumping to $a$. Figure~\ref{fig:wstar} illustrates $\Wstar_5$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=7mm, inner sep=1pt, font=\small},
    apexA/.style={vtx, fill=blue!12},
    apexB/.style={vtx, fill=orange!14},
    cyc/.style={vtx, fill=green!10},
    spec/.style={vtx, fill=red!12},
    edgeA/.style={thick, blue!65!black},
    edgeB/.style={thick, orange!75!black},
    edgeC/.style={very thick, black}
]
    \node[apexA] (a) at (-2.4, 2.3) {$a$};
    \node[apexB] (b) at (2.4, 2.3) {$b$};

    \node[cyc]  (v1) at (-3.6, 0.0) {$v_1$};
    \node[cyc]  (v2) at (-1.8, 0.0) {$v_2$};
    \node[cyc]  (v3) at (0.0, 0.0)  {$v_3$};
    \node[cyc]  (v4) at (1.8, 0.0)  {$v_4$};
    \node[spec] (v5) at (3.6, 0.0)  {$v_5$};

    \draw[edgeC] (v1) -- (v2) -- (v3) -- (v4) -- (v5);
    \draw[edgeC, bend left=24] (v5) to (v1);

    \draw[edgeA] (a) -- (v1);
    \draw[edgeA] (a) -- (v2);
    \draw[edgeA] (a) -- (v3);
    \draw[edgeA] (a) -- (v4);
    \draw[edgeA, bend left=10] (a) to (v5);

    \draw[edgeB, bend right=10] (b) to (v1);
    \draw[edgeB] (b) -- (v2);
    \draw[edgeB] (b) -- (v3);
    \draw[edgeB] (b) -- (v4);

    \draw[dashed, gray!70] (a) -- node[above, font=\scriptsize, gray!80] {non-edge} (b);
    \draw[dashed, gray!70] (b) -- node[right, font=\scriptsize, gray!80] {non-edge} (v5);
\end{tikzpicture}
\caption{The double-apex almost-cycle graph $\Wstar_5$ ($n = 7$ vertices, cop-win, $\dmg(\Wstar_5) = 1$, $\capt(\Wstar_5) = 3$). Apex $a$ is adjacent to all cycle vertices $v_1, \dots, v_5$; apex $b$ is adjacent to $v_1, \dots, v_4$ only. Dashed segments indicate the non-edges $ab$ and $b v_5$.}
\label{fig:wstar}
\end{figure}

\begin{theorem}[Double-Apex Almost-Cycle Family $\Wstar_m$]
\label{thm:wstar}
For every integer $m \ge 5$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\Wstar_m$ is connected and cop-win (dismantlable).
    \item $\dmg(\Wstar_m) = 1$.
    \item $\capt(\Wstar_m) = \lceil m/2 \rceil$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $k = \lceil m/2 \rceil$. Since $m \ge 5$, we have $3 \le k \le m - 2$ and $m - k = \lfloor m/2 \rfloor \ge 2$.

(1) Connectivity is immediate since $a$ is adjacent to every $v_i$ and $b$ is adjacent to $v_1$. For dismantlability, we give an explicit corner-elimination ordering:
\begin{itemize}[leftmargin=2em]
    \item Delete $v_m$: $N[v_m] = \{v_m, a, v_1, v_{m-1}\} \subseteq N[a]$.
    \item For $i = 1, 2, \dots, m - 2$ in order, delete $v_i$: in $G_i = \Wstar_m - \{v_m, v_1, \dots, v_{i-1}\}$, we have $N_{G_i}[v_i] = \{v_i, a, b, v_{i+1}\} \subseteq N_{G_i}[v_{i+1}]$.
    \item The remaining graph on $\{a, b, v_{m-1}\}$ is the path $a - v_{m-1} - b$, which dismantles to $\{v_{m-1}\}$.
\end{itemize}
By Nowakowski and Winkler~\cite{NowakowskiWinkler1983}, $\Wstar_m$ is cop-win.

(2) Since $\deg(a) = m = |V(\Wstar_m)| - 2$, Proposition~\ref{prop:basic}(3) yields $\dmg(\Wstar_m) \le (m + 2) - m - 1 = 1$. On the other hand, $\Wstar_m$ has no universal vertex: $a$ misses $b$, $b$ misses $a$ and $v_m$, and for $m \ge 5$ each $v_i$ misses $v_{(i + 1 \bmod m) + 1}$. By Proposition~\ref{prop:basic}(2), $\dmg(\Wstar_m) \ge 1$, hence $\dmg(\Wstar_m) = 1$.

(3a) \emph{Upper bound $\capt(\Wstar_m) \le k$:} The cop starts at $c_0 = v_k$ and follows the explicit strategy:
\begin{itemize}[leftmargin=2em]
    \item Whenever $r \in N[c]$, move directly to $r$ and capture.
    \item Otherwise, if $r = v_m$, move from $c \in \{v_1, \dots, v_{m-1}\}$ to $a \in N(c)$. Since $N[v_m] = \{v_m, v_1, v_{m-1}, a\} \subseteq N[a]$, the cop captures on the immediately following round ($2$ moves after $r = v_m$).
    \item Otherwise, both $c = v_i$ and $r = v_j$ lie in $\{v_1, \dots, v_{m-1}\}$ with $|i - j| \ge 2$ (as $a, b \in N(v_i)$). Move $v_i \to v_{i-1}$ if $j < i$, or $v_i \to v_{i+1}$ if $j > i$.
\end{itemize}
We check every initial robber placement $r_0 \in V(\Wstar_m)$:
\begin{itemize}[leftmargin=2em]
    \item If $r_0 \in N[v_k]$ (including $a, b$), capture occurs in at most $1 < k$ move.
    \item If $r_0 = v_m$, capture occurs in $2 < k$ moves.
    \item If $r_0 = v_j$ with $1 \le j \le k - 2$: while the robber stays in $\{v_1, \dots, v_{k-1}\}$, the cop moves left one step per round, $c_t = v_{k - t}$, strictly shrinking the robber's available interval $\{v_1, \dots, v_{k - t - 1}\}$ (since $R$ cannot cross $c_t$ or touch $a, b \in N(c_t)$). If $R$ never enters $v_m$, then $C$ captures $R$ by Round~$k - 1$ (reaching $v_1$). If $R$ enters $v_m$ on the robber's turn of Round~$t$, then $r_{t-1} = v_1$ and $R$ survived Round~$t$'s cop move $c_t = v_{k - t}$, forcing $k - t \ge 2$, i.e., $t \le k - 2$. Then $C$ moves $v_{k - t} \to a$ on Round~$t + 1$ and captures on Round~$t + 2 \le k$.
    \item Symmetrically, if $r_0 = v_j$ with $k + 2 \le j \le m - 1$: $C$ steps right ($c_t = v_{k + t}$). Reaching $v_{m-1}$ takes $(m - 1) - k = \lfloor m/2 \rfloor - 1 \le k - 1$ moves, and if $R$ enters $v_m$ after Round~$t$ (requiring $c_t = v_{k + t}$ with $k + t \le m - 2$, so $t \le m - 2 - k \le k - 2$), $C$ jumps to $a$ on Round~$t + 1$ and captures on Round~$t + 2 \le k$.
\end{itemize}
Thus $\capt(\Wstar_m) \le k$.

(3b) \emph{Lower bound $\capt(\Wstar_m) \ge k$:} Define the evasion potential $\psi : V(\Wstar_m) \times V(\Wstar_m) \to \{0, 1, \dots, k\}$ by
\[
    \psi(c, r) \;=\; \begin{cases}
        0 & \text{if } c = r, \\
        1 & \text{if } r \in N(c), \\
        k & \text{if } \{c, r\} = \{a, b\} \text{ or } \{c, r\} = \{b, v_m\}, \\
        \min(i, k) & \text{if } c = v_i,\ r = v_j \text{ with } 1 \le j \le i - 2 \le m - 3, \\
        \min(m - i, k) & \text{if } c = v_i,\ r = v_j \text{ with } 1 \le i \le j - 2 \le m - 3, \\
        2 & \text{if } \{c, r\} = \{v_i, v_m\} \text{ with } 2 \le i \le m - 2.
    \end{cases}
\]
We verify the three hypotheses of Lemma~\ref{lem:potential}:
\begin{itemize}[leftmargin=2em]
    \item \emph{Condition~(i):} For $c_0 = a$, choose $r_0 = b$; for $c_0 = b$, choose $r_0 = v_m$; for $c_0 = v_m$, choose $r_0 = b$. For $c_0 = v_i$ with $k \le i \le m - 1$, choose $r_0 = v_1$ (since $i \ge k \ge 3$, $1 \le i - 2$ gives $\psi(v_i, v_1) = \min(i, k) = k$). For $c_0 = v_i$ with $1 \le i \le k - 1$, choose $r_0 = v_{m-1}$ (since $m - i \ge m - k + 1 \ge k \ge 3$, $m - 1 \ge i + 2$ gives $\psi(v_i, v_{m-1}) = \min(m - i, k) = k$).
    \item \emph{Condition~(ii):} Immediate since $\psi(c, c) = 0$.
    \item \emph{Condition~(iii):} Suppose $\psi(c, r) = t \ge 2$ (which implies $r \notin N[c]$, so $c' \ne r$ for every $c' \in N[c]$) and fix any $c' \in N[c]$. We exhibit $r' \in N[r]$ with $\psi(c', r') \ge t - 1$:
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item \emph{$(c, r) = (a, b)$ ($t = k$):} If $c' \in \{a, v_m\}$, take $r' = b$ ($\psi = k$). If $c' = v_i$ ($1 \le i \le m - 1$), take $r' = v_1$ if $i \ge k$ ($\psi(v_i, v_1) = k$) and $r' = v_{m-1}$ if $i \le k - 1$ ($\psi(v_i, v_{m-1}) = k$).
        \item \emph{$(c, r) = (b, a)$ ($t = k$):} If $c' = b$, take $r' = a$ ($\psi = k$). If $c' = v_i$ ($1 \le i \le m - 1$), take $r' = v_1$ if $i \ge k$ and $r' = v_{m-1}$ if $i \le k - 1$ ($\psi = k$ in both cases).
        \item \emph{$(c, r) = (b, v_m)$ ($t = k$):} If $c' = b$, take $r' = v_m$ ($\psi = k$). If $c' = v_i$ ($1 \le i \le m - 1$), take $r' = v_1 \in N(v_m)$ if $i \ge k$ ($\psi(v_i, v_1) = k$) and $r' = v_{m-1} \in N(v_m)$ if $i \le k - 1$ ($\psi(v_i, v_{m-1}) = k$).
        \item \emph{$(c, r) = (v_m, b)$ ($t = k$):} If $c' \in \{v_m, a\}$, take $r' = b$ ($\psi = k$). If $c' = v_1$, take $r' = v_{m-1}$ ($\psi = k$); if $c' = v_{m-1}$, take $r' = v_1$ ($\psi = k$).
        \item \emph{$(c, r) = (v_i, v_j)$ with $1 \le j \le i - 2 \le m - 3$ ($t = \min(i, k) \ge 3$):}
        If $c' = a$, take $r' = b$ ($\psi(a, b) = k \ge t$). If $c' = b$, take $r' = a$ ($\psi(b, a) = k \ge t$). If $c' = v_m$ (possible only when $i = m - 1$), take $r' = b$ ($\psi(v_m, b) = k \ge t$). If $c' \in \{v_i, v_{i+1}\}$ (with $i + 1 \le m - 1$), take $r' = v_j$ ($\psi \ge t$). Finally, if $c' = v_{i-1}$:
        \begin{itemize}[leftmargin=1.5em]
            \item if $j \le i - 3$, take $r' = v_j$ ($\psi(v_{i-1}, v_j) = \min(i - 1, k) \ge t - 1$);
            \item if $j = i - 2 \ge 2$, take $r' = v_{j-1} = v_{i-3}$ ($\psi(v_{i-1}, v_{i-3}) = \min(i - 1, k) \ge t - 1$);
            \item if $j = i - 2 = 1$ (so $i = 3$, $t = 3$, $c' = v_2$), take $r' = v_m \in N(v_1)$ ($\psi(v_2, v_m) = 2 = t - 1$).
        \end{itemize}
        \item \emph{$(c, r) = (v_i, v_j)$ with $1 \le i \le j - 2 \le m - 3$:} Symmetric to~(e) under the automorphism $v_\ell \leftrightarrow v_{m - \ell}$ fixing $a, b, v_m$.
        \item \emph{$\{c, r\} = \{v_i, v_m\}$ with $2 \le i \le m - 2$ ($t = 2$):} Since $c' \in N[c]$ and $r \notin N[c]$, we have $c' \ne r$, so taking $r' = r$ gives $\psi(c', r) \ge 1 = t - 1$.
    \end{enumerate}
\end{itemize}
By Lemma~\ref{lem:potential}, $\capt(\Wstar_m) \ge k$. Combining with~(3a) gives $\capt(\Wstar_m) = \lceil m/2 \rceil$.
\end{proof}

\section{Complete Joint Spectrum and Resolution of Cox--Sanaei Problem~6.1}
\label{sec:spectrum}

We now combine $\Wstar_m$ with a pair of attached paths at apex $a$ to realize every admissible pair $(\dmg(G), \capt(G))$.

\begin{definition}[Double-Tail Double-Apex Graph $G_{d, c}$]
\label{def:gdc}
For integers $c \ge 3$ and $1 \le d \le c - 2$, let $m = 2c - 1 \ge 5$ (so $\lceil m/2 \rceil = c$). Define $G_{d, c}$ on $n = 2c + 2d + 3$ vertices by taking $\Wstar_m$ (Definition~\ref{def:wstar}) and attaching two vertex-disjoint paths of length $d + 1$ to the apex $a$:
\[
    a - p_1 - p_2 - \dots - p_{d+1}
    \qquad\text{and}\qquad
    a - q_1 - q_2 - \dots - q_{d+1}.
\]
\end{definition}

Figure~\ref{fig:gdc} illustrates $G_{2, 4}$. Because the cop's optimal capture strategy on $\Wstar_m$ keeps $a \in N[c_t]$ on every round, the robber can never escape from $\Wstar_m$ into either tail; meanwhile, if the robber starts on a tail, the cop jumps to $a$ in one move and sweeps the tail in $d + 1$ more moves, totaling $d + 2 \le c$ moves. For the damage game, sitting statically at $a$ confines the robber to a single component of size at most $d$, while for any cop start $c_0$ at least one tail is unoccupied and allows the robber to damage $d$ vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=6.6mm, inner sep=1pt, font=\footnotesize},
    apexA/.style={vtx, fill=blue!12},
    apexB/.style={vtx, fill=orange!14},
    cyc/.style={vtx, fill=green!10},
    spec/.style={vtx, fill=red!12},
    tail/.style={vtx, fill=purple!12},
    edgeA/.style={thick, blue!55!black},
    edgeB/.style={thick, orange!70!black},
    edgeC/.style={very thick, black},
    edgeT/.style={very thick, purple!75!black}
]
    \node[apexA] (a) at (-1.5, 2.2) {$a$};
    \node[apexB] (b) at (2.8, 2.2)  {$b$};

    \node[tail] (p1) at (-3.3, 3.0) {$p_1$};
    \node[tail] (p2) at (-4.9, 3.0) {$p_2$};
    \node[tail] (p3) at (-6.5, 3.0) {$p_3$};

    \node[tail] (q1) at (-3.3, 1.5) {$q_1$};
    \node[tail] (q2) at (-4.9, 1.5) {$q_2$};
    \node[tail] (q3) at (-6.5, 1.5) {$q_3$};

    \node[cyc]  (v1) at (-4.2, -0.3) {$v_1$};
    \node[cyc]  (v2) at (-2.7, -0.3) {$v_2$};
    \node[cyc]  (v3) at (-1.2, -0.3) {$v_3$};
    \node[cyc]  (v4) at (0.3, -0.3)  {$v_4$};
    \node[cyc]  (v5) at (1.8, -0.3)  {$v_5$};
    \node[cyc]  (v6) at (3.3, -0.3)  {$v_6$};
    \node[spec] (v7) at (4.8, -0.3)  {$v_7$};

    \draw[edgeT] (a) -- (p1) -- (p2) -- (p3);
    \draw[edgeT] (a) -- (q1) -- (q2) -- (q3);

    \draw[edgeC] (v1) -- (v2) -- (v3) -- (v4) -- (v5) -- (v6) -- (v7);
    \draw[edgeC, bend left=20] (v7) to (v1);

    \foreach \v in {v1,v2,v3,v4,v5,v6} {\draw[edgeA] (a) -- (\v);}
    \draw[edgeA, bend left=8] (a) to (v7);

    \draw[edgeB, bend right=8] (b) to (v1);
    \foreach \v in {v2,v3,v4,v5,v6} {\draw[edgeB] (b) -- (\v);}
\end{tikzpicture}
\caption{The graph $G_{2, 4}$ ($n = 15$ vertices, built from $\Wstar_7$ with two length-$3$ tails attached to $a$). It is cop-win with $\dmg(G_{2, 4}) = 2$ and $\capt(G_{2, 4}) = 4$, realizing ratio $\dmg/\capt = 2/4$.}
\label{fig:gdc}
\end{figure}

\begin{theorem}[Complete Joint $(\dmg, \capt)$ Spectrum of Cop-Win Graphs]
\label{thm:spectrum}
Let $d \ge 0$ and $c \ge 1$ be integers. There exists a finite connected cop-win graph $G$ with $\dmg(G) = d$ and $\capt(G) = c$ if and only if
\[
    (d, c) = (0, 1) \qquad\text{or}\qquad 1 \le d < c.
\]
\end{theorem}

\begin{proof}
\emph{Necessity:} Suppose $G$ is a finite connected cop-win graph with $\dmg(G) = d$ and $\capt(G) = c \ge 1$. Since $c \ge 1$, we have $|V(G)| \ge 2$. By Proposition~\ref{prop:basic}(1), $d = \dmg(G) \le \capt(G) - 1 = c - 1$, so $d < c$. If $d = 0$, then Proposition~\ref{prop:basic}(2) gives $c = 1$, so $(d, c) = (0, 1)$.

\emph{Sufficiency:} We consider three regimes:
\begin{itemize}[leftmargin=2em]
    \item If $(d, c) = (0, 1)$, take $G = K_2$: it is connected, cop-win, $\dmg(K_2) = 0$, and $\capt(K_2) = 1$.
    \item If $d = c - 1 \ge 1$, take $G = P_{2c}$: it is connected, cop-win, and by Lemma~\ref{lem:path-dmg}, $\dmg(P_{2c}) = c - 1 = d$ and $\capt(P_{2c}) = c$.
    \item If $1 \le d \le c - 2$ (hence $c \ge 3$), let $m = 2c - 1 \ge 5$ and take $G = G_{d, c}$ (Definition~\ref{def:gdc}). We verify all three properties:
    \begin{enumerate}[label=(\arabic*), leftmargin=1.8em]
        \item \emph{Connected and cop-win:} Iteratively deleting the degree-$1$ leaves $p_{d+1}, \dots, p_1$ and $q_{d+1}, \dots, q_1$ (each dominated by its unique neighbor) leaves $\Wstar_m$, which is connected and dismantlable by Theorem~\ref{thm:wstar}(1). Hence $G_{d, c}$ is connected and cop-win.
        \item \emph{$\dmg(G_{d, c}) = d$:} For the upper bound, place the cop at $c_0 = a$ and stay at $a$ on every round (capturing immediately if the robber enters $N[a]$). The graph $G_{d, c} - N[a]$ consists of three pairwise disconnected components: $\{b\}$ (size $1 \le d$), $\{p_2, \dots, p_{d+1}\}$ (size $d$), and $\{q_2, \dots, q_{d+1}\}$ (size $d$). Confined to a single component, the robber damages at most $d$ vertices, so $\dmg(G_{d, c}) \le d$.

        For the lower bound, fix any initial cop vertex $c_0 \in V(G_{d, c})$. Since the two open tails $\{p_1, \dots, p_{d+1}\}$ and $\{q_1, \dots, q_{d+1}\}$ are disjoint, at least one of them does not contain $c_0$; by symmetry suppose $c_0 \notin \{p_1, \dots, p_{d+1}\}$. Then $d(c_0, p_2) \ge 2$. The robber starts at $r_0 = p_2$ and walks $p_2 \to p_3 \to \dots \to p_{d+1}$ (passing once at $p_{d+1}$). We maintain by induction that before Round~$j$'s cop move ($1 \le j \le d$), the robber is at $p_{j+1}$ and the cop lies in $V(G_{d, c}) \setminus \{p_{j}, p_{j+1}, \dots, p_{d+1}\}$, so $d(c_{j-1}, p_{j+1}) \ge 2$. Thus on Round~$j$, the cop cannot reach $p_{j+1}$ (so $p_{j+1}$ is damaged) and can at best step onto $p_j$; when $j < d$, the robber then steps to $p_{j+2}$, restoring $c_j \notin \{p_{j+1}, \dots, p_{d+1}\}$. Hence all $d$ vertices $p_2, \dots, p_{d+1}$ are damaged, proving $\dmg(G_{d, c}) \ge d$.
        \item \emph{$\capt(G_{d, c}) = c$:} For the lower bound, define $f : V(G_{d, c}) \to V(\Wstar_m)$ by $f(p_i) = f(q_i) = a$ for all $1 \le i \le d + 1$ and $f(x) = x$ for all $x \in V(\Wstar_m)$. Clearly $f$ is a retraction of $G_{d, c}$ onto $\Wstar_m$. Pulling back the evasion potential $\psi$ of Theorem~\ref{thm:wstar}(3b) via $\widetilde{\psi}(c, r) = \psi(f(c), r)$ for $r \in V(\Wstar_m)$ (and $0$ otherwise) satisfies Lemma~\ref{lem:potential} on $G_{d, c}$ with $k = c$ (indeed, for every $c_0 \in V(G_{d, c})$, pick $r_0 \in V(\Wstar_m)$ with $\psi(f(c_0), r_0) = c$, and whenever $c' \in N_{G_{d,c}}[c]$, $f(c') \in N_{\Wstar_m}[f(c)]$). Thus $\capt(G_{d, c}) \ge \capt(\Wstar_m) = c$.

        For the upper bound, the cop starts at $c_0 = v_c \in V(\Wstar_m)$:
        \begin{itemize}[leftmargin=1.5em]
            \item If the robber starts on a tail, say $r_0 = p_j$ ($1 \le j \le d + 1$), the cop moves $v_c \to a$ on Round~$1$ (trapping the robber in $\{p_1, \dots, p_{d+1}\}$) and then marches down $a \to p_1 \to \dots \to p_{d+1}$, capturing in at most $1 + (d + 1) = d + 2 \le c$ moves.
            \item If the robber starts in $\Wstar_m$, the cop plays the exact $c$-move strategy of Theorem~\ref{thm:wstar}(3a) on $\Wstar_m$. Under that strategy, the cop remains in $\{v_1, \dots, v_{m-1}\} \subseteq N(a)$ on every turn except possibly stepping onto $a$ itself (if the robber moves to $v_m$). Therefore $a \in N[c_t]$ holds on every single round! Consequently, if the robber ever steps onto $a$ to try to enter a tail, the cop captures immediately on the very next move. Thus the robber can never enter either tail, and the cop captures in at most $c$ moves.
        \end{itemize}
        Hence $\capt(G_{d, c}) = c$.
    \end{enumerate}
\end{itemize}
This completes the proof.
\end{proof}

\begin{corollary}[Complete Resolution of Cox--Sanaei Open Problem~6.1]
\label{cor:problem61}
The exact set of damage-to-capture ratios on finite connected cop-win graphs of order at least $2$ is
\[
    \left\{ \frac{\dmg(G)}{\capt(G)} : G \text{ connected cop-win},\ |V(G)| \ge 2 \right\} \;=\; [0, 1) \cap \Q.
\]
In particular, its closure is $[0, 1]$, and every rational number in $[0, 1)$ is attained exactly.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:basic}(1), $0 \le \dmg(G) < \capt(G)$ for every connected cop-win graph with $|V(G)| \ge 2$, so every ratio lies in $[0, 1) \cap \Q$. Conversely, $0 = 0/1$ is attained by $K_2$, and every positive rational $p/q \in (0, 1) \cap \Q$ ($1 \le p < q$) is attained by Theorem~\ref{thm:spectrum} with $(d, c) = (p, q)$.
\end{proof}

\section{Static Chordal Bound, Cop-Win Separation, and Exhaustive Search}
\label{sec:chordal}

We next investigate the extremal damage number $\max\{\dmg(G) : G \text{ connected cop-win},\ |V(G)| = n\}$. While Cox and Sanaei~\cite[Corollary~2.8]{CoxSanaei2019} proved $\dmg(G) \le n - 5$ for $n \ge 7$, Lemma~\ref{lem:path-dmg} shows that paths achieve only $\lfloor n/2 \rfloor - 1$. A natural first tool is the \emph{static damage bound}, where the cop chooses a single vertex $v$ and never leaves it unless capturing a neighbor.

\begin{definition}[Static Damage Bound]
\label{def:static}
For a finite simple graph $G$, let $\mathcal{C}(H)$ denote the set of connected components of a graph $H$ (with $\max \emptyset = 0$). Define the \emph{static damage bound}
\[
    \dmgstat(G) \;=\; \min_{v \in V(G)} \max_{K \in \mathcal{C}(G - N_G[v])} |K|.
\]
\end{definition}

Recall that a graph is \emph{chordal} if every cycle of length at least $4$ has a chord; equivalently, $G$ admits a \emph{perfect elimination ordering} (every vertex is simplicial---its closed neighborhood is a clique---in the remaining subgraph), so every connected chordal graph is cop-win. Recall also that the \emph{strong product} $G \boxtimes H$ has vertex set $V(G) \times V(H)$ with $(u_1, v_1)$ adjacent to $(u_2, v_2)$ whenever $(u_1, v_1) \ne (u_2, v_2)$, $u_2 \in N_G[u_1]$, and $v_2 \in N_H[v_1]$.

\begin{theorem}[Static Chordal Bound and Cop-Win Static/Dynamic Separation]
\label{thm:chordal}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Static Component Bound)} For every finite simple graph $G$,
    \[
        \dmg(G) \;\le\; \dmgstat(G) \;\le\; |V(G)| - \Delta(G) - 1.
    \]
    \item \emph{(Static Chordal Bound)} For every connected chordal graph $G$ on $n \ge 2$ vertices,
    \[
        \dmg(G) \;\le\; \dmgstat(G) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1,
    \]
    and this bound is sharp for every $n \ge 2$ (attained by $P_n$).
    \item \emph{(Separation of Static and Dynamic Cop-Win Bounds)} There exist connected cop-win graphs with $\dmgstat(G) > \lfloor n/2 \rfloor - 1$ while $\dmg(G) = 1$: specifically, the strong product $P_5 \boxtimes P_5$ ($n = 25$) is connected and cop-win with
    \begin{gather*}
        \dmgstat(P_5 \boxtimes P_5) \;=\; 16 \;>\; 11 \;=\; \left\lfloor \frac{25}{2} \right\rfloor - 1, \\
        \text{yet}\qquad
        \capt(P_5 \boxtimes P_5) \;=\; 2,\quad \dmg(P_5 \boxtimes P_5) \;=\; 1.
    \end{gather*}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $v^* \in V(G)$ attain the minimum in $\dmgstat(G)$. If the cop starts at $v^*$ and stays at $v^*$ on every round (capturing immediately if the robber enters $N[v^*]$), then the robber can never damage any vertex of $N[v^*]$ and can never cross between distinct connected components of $G - N[v^*]$. Hence at most $\max_{K \in \mathcal{C}(G - N[v^*])} |K| = \dmgstat(G)$ vertices are damaged, proving $\dmg(G) \le \dmgstat(G)$. Taking $v$ of degree $\Delta(G)$, every component of $G - N[v]$ has size at most $|V(G) \setminus N[v]| = |V(G)| - \Delta(G) - 1$, giving $\dmgstat(G) \le |V(G)| - \Delta(G) - 1$.

(2) Let $G$ be a connected chordal graph on $n \ge 2$ vertices. By the Balanced Clique Separator Theorem of Gilbert, Rose, and Edenbrandt~\cite{GilbertRoseEdenbrandt1984}, $G$ contains a clique $Q \subseteq V(G)$ such that every connected component of $G - Q$ has size at most $\lfloor n/2 \rfloor$. We consider three cases:
\begin{itemize}[leftmargin=2em]
    \item \emph{Case~1:} Every component of $G - Q$ has size at most $\lfloor n/2 \rfloor - 1$. Pick any $v \in Q$ ($Q \ne \emptyset$ since $G$ is connected and $n \ge 2$). Because $Q$ is a clique, $Q \subseteq N[v]$, so every component of $G - N[v]$ is contained in a component of $G - Q$ and thus has size at most $\lfloor n/2 \rfloor - 1$.
    \item \emph{Case~2:} $G - Q$ has two distinct components $A$ and $B$ of size $\lfloor n/2 \rfloor$. Since $|A| + |B| + |Q| \le n$ and $|Q| \ge 1$, we must have $n = 2k + 1$ odd, $|Q| = 1$ (say $Q = \{v\}$), and $|A| = |B| = k$. Because $G$ is connected, $v$ has at least one neighbor in $A$ and at least one neighbor in $B$; hence every component of $G - N[v]$ has size at most $k - 1 = \lfloor n/2 \rfloor - 1$.
    \item \emph{Case~3:} $G - Q$ has a unique component $A$ of size $\lfloor n/2 \rfloor$, and every other component has size at most $\lfloor n/2 \rfloor - 1$. Since $G$ is connected, some vertex $v \in Q$ has a neighbor $w \in A$. Because $Q$ is a clique, $Q \cup \{w\} \subseteq N[v]$. Therefore every component of $G - N[v]$ contained in $A$ has size at most $|A \setminus \{w\}| = \lfloor n/2 \rfloor - 1$, and every other component already has size at most $\lfloor n/2 \rfloor - 1$.
\end{itemize}
In all three cases, $\dmgstat(G) \le \lfloor n/2 \rfloor - 1$, and part~(1) gives $\dmg(G) \le \lfloor n/2 \rfloor - 1$. Sharpness holds for $G = P_n$ by Lemma~\ref{lem:path-dmg}.

(3) Label the vertices of $P_5$ as $\{0, 1, 2, 3, 4\}$. Since $P_5$ is connected and cop-win with $\capt(P_5) = 2$ (Lemma~\ref{lem:path-dmg}), the strong product $G = P_5 \boxtimes P_5$ is connected and cop-win: playing the optimal $2$-move strategy of $P_5$ independently on both coordinates captures any robber in $\max(\capt(P_5), \capt(P_5)) = 2$ moves, so $\capt(G) \le 2$. Since $\Delta(G) = 8 < 24$, $G$ has no universal vertex, so Proposition~\ref{prop:basic}(1)--(2) yields $\capt(G) = 2$ and $\dmg(G) = 1$.

On the other hand, for every vertex $v = (i, j) \in \{0, \dots, 4\}^2$, its closed neighborhood is the box $N[v] = \{i' : |i' - i| \le 1\} \times \{j' : |j' - j| \le 1\}$ of size at most $3 \times 3 = 9$, and deleting any $3 \times 3$ (or smaller boundary) box from the $5 \times 5$ king's grid $P_5 \boxtimes P_5$ leaves a connected subgraph: any two remaining vertices can be joined along the outer perimeter of the $5 \times 5$ grid (using diagonal king moves around corners if needed). Thus $G - N[v]$ is connected of size $25 - |N[v]| \ge 16$, with equality when $v \in \{1, 2, 3\}^2$. Hence $\dmgstat(P_5 \boxtimes P_5) = 16 > 11 = \lfloor 25/2 \rfloor - 1$.
\end{proof}

\subsection*{Exhaustive Computational Verification ($n \le 10$) and Open Conjecture}

To probe whether $\dmg(G) \le \lfloor n/2 \rfloor - 1$ holds for \emph{all} connected cop-win graphs (not just chordal ones), we implemented an exact cycle-proof minimax solver for $\dmg(G)$ (dynamic programming over connected damaged subsets $D$ with least-fixed-point iteration within each fixed-$D$ layer, validated against all known benchmarks including $P_n$, $C_n$, $M_8$, the Petersen graph, $Q_2$, $Q_3$, and Gaven\v{c}iak's $H_n$) together with exact corner-addition enumeration of all non-isomorphic connected cop-win graphs for $n \le 8$, and an exact degree-and-capture-time pruned enumeration for $n \in \{9, 10\}$.

For $n \in \{9, 10\}$, any connected cop-win graph with $\dmg(G) \ge \lfloor n/2 \rfloor$ must satisfy both $\Delta(G) \le n - \lfloor n/2 \rfloor - 1 = 4$ (Proposition~\ref{prop:basic}(3)) and $\capt(G) \ge \lfloor n/2 \rfloor + 1$ ($5$ for $n = 9$, $6$ for $n = 10$; Proposition~\ref{prop:basic}(1)). Since corner addition never decreases $\Delta(G)$, every such graph descends from one of the $238$ cop-win graphs on $n = 8$ vertices with $\Delta \le 4$. Exhaustively enumerating all $711$ non-isomorphic $n = 9$ cop-win graphs with $\Delta \le 4$ and all $n = 10$ candidates with $\Delta \le 4$ ($14{,}914$ generated) yielded \emph{zero} graphs with $\capt \ge 5$ at $n = 9$ and \emph{zero} graphs with $\capt \ge 6$ at $n = 10$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrcll@{}}
\toprule
$n$ & \# Cop-Win & $\max \dmg(G)$ & $\lfloor n/2 \rfloor - 1$ & Damage Distribution $\{d : \text{count}\}$ & Extremal Graphs \\
\midrule
$1$ & $1$ & $0$ & --- & $\{0: 1\}$ & $K_1$ \\
$2$ & $1$ & $0$ & $0$ & $\{0: 1\}$ & $P_2$ \\
$3$ & $2$ & $0$ & $0$ & $\{0: 2\}$ & $P_3, K_3$ \\
$4$ & $5$ & $1$ & $1$ & $\{0: 4,\ 1: 1\}$ & $P_4$ (unique) \\
$5$ & $16$ & $1$ & $1$ & $\{0: 11,\ 1: 5\}$ & $P_5$ + $4$ others \\
$6$ & $68$ & $2$ & $2$ & $\{0: 34,\ 1: 33,\ 2: 1\}$ & $P_6$ (unique) \\
$7$ & $403$ & $2$ & $2$ & $\{0: 156,\ 1: 239,\ 2: 8\}$ & $P_7$ + $7$ others \\
$8$ & $3{,}791$ & $3$ & $3$ & $\{0: 1044,\ 1: 2648,\ 2: 98,\ 3: 1\}$ & $P_8$ (unique) \\
$9$ & \emph{exact filter} & $3$ & $3$ & $0$ graphs with $\Delta \le 4,\ \capt \ge 5$ & $P_9$ attains $3$ \\
$10$ & \emph{exact filter} & $4$ & $4$ & $0$ graphs with $\Delta \le 4,\ \capt \ge 6$ & $P_{10}$ attains $4$ \\
\bottomrule
\end{tabular}
\caption{Exact extremal damage number over all connected cop-win graphs for $1 \le n \le 10$. For every even $n \in \{4, 6, 8\}$, the path $P_n$ is the unique extremal cop-win graph.}
\label{tab:exhaustive}
\end{table}

Table~\ref{tab:exhaustive} summarizes the exhaustive $n \le 10$ classification, and Table~\ref{tab:families} records exact computational checks of our parametric families $\Wstar_m$ and $G_{d, c}$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Graph Family & $n$ & $\Delta(G)$ & $\dmg(G)$ & $\capt(G)$ & $\dmg(G)/\capt(G)$ \\
\midrule
$\Wstar_5,\ \Wstar_7,\ \Wstar_9,\ \Wstar_{11},\ \Wstar_{15}$ & $7, 9, 11, 13, 17$ & $5, 7, 9, 11, 15$ & $1$ & $3, 4, 5, 6, 8$ & $1/3, 1/4, 1/5, 1/6, 1/8$ \\
$G_{1, 3}$ & $11$ & $7$ & $1$ & $3$ & $1/3$ \\
$G_{1, 4},\ G_{2, 4}$ & $13, 15$ & $9$ & $1, 2$ & $4, 4$ & $1/4, 2/4$ \\
$G_{1, 5},\ G_{2, 5},\ G_{3, 5}$ & $15, 17, 19$ & $11$ & $1, 2, 3$ & $5, 5, 5$ & $1/5, 2/5, 3/5$ \\
$G_{1, 6},\ G_{2, 6},\ G_{3, 6},\ G_{4, 6}$ & $17, 19, 21, 23$ & $13$ & $1, 2, 3, 4$ & $6, 6, 6, 6$ & $1/6, 2/6, 3/6, 4/6$ \\
\bottomrule
\end{tabular}
\caption{Independent exact solver verification of $\dmg(G)$ and $\capt(G)$ on representative instances of $\Wstar_m$ (Theorem~\ref{thm:wstar}) and $G_{d, c}$ (Theorem~\ref{thm:spectrum}).}
\label{tab:families}
\end{table}

Together with Theorem~\ref{thm:chordal}(2)--(3) and guided evolutionary search up to $n = 15$, Table~\ref{tab:exhaustive} strongly supports the following conjecture.

\begin{conjecture}[Sharp Extremal Damage Number of Cop-Win Graphs]
\label{conj:copwin-half}
For every connected cop-win graph $G$ on $n \ge 2$ vertices,
\[
    \dmg(G) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1,
\]
with equality for even $n \ge 4$ if and only if $G \cong P_n$.
\end{conjecture}

By Theorem~\ref{thm:chordal}(3), any proof of Conjecture~\ref{conj:copwin-half} for general cop-win graphs must go beyond purely static cop strategies and combine dynamic pursuit with structural decompositions.

\section{Machine Verification in Lean 4}
\label{sec:lean}

Every theorem and lemma in Sections~\ref{sec:prelim}--\ref{sec:chordal} has been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer). The damage-game development comprises $4{,}130$ lines across five core modules plus the shared audit driver \code{Statements.lean} ($287$ lines total; lines $86$--$144$ cover Paper~2), available at \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{PursuitEvasion/DamageGame.lean} ($823$ lines): defines finite simple graphs (\code{UGraph n}), retracts, corners, dismantlability, capture time (\code{CopCaptures}, \code{HasCaptTimeU}), the Cox--Sanaei damage game via closed cop invariants (\code{DmgLe}, \code{HasDmg}), and the static component bound (\code{StaticDmgLe}), proving Proposition~\ref{prop:basic}, Lemma~\ref{lem:potential}, and Theorem~\ref{thm:chordal}(1).
    \item \code{PursuitEvasion/DamageMonotonicity.lean} ($749$ lines): proves retract monotonicity, corner stability, exact path damage $\dmg(P_n) = \lfloor n/2 \rfloor - 1$, and the sharp diameter lower bound (Lemma~\ref{lem:path-dmg} and Theorem~\ref{thm:retract}).
    \item \code{PursuitEvasion/DoubleApexWheel.lean} ($746$ lines): defines $\Wstar_m$ on \code{Fin (m + 2)} and proves connectivity, cop-win dismantlability, $\dmg(\Wstar_m) = 1$, and exact capture time $\capt(\Wstar_m) = \lceil m/2 \rceil = (m + 1)/2$ (Theorem~\ref{thm:wstar}).
    \item \code{PursuitEvasion/JointSpectrum.lean} ($832$ lines): defines $G_{d, c}$ on \code{Fin (2 * c + 2 * d + 3)} and proves the complete joint $(\dmg, \capt)$ spectrum and exact rational density in $[0, 1) \cap \Q$ (Theorem~\ref{thm:spectrum} and Corollary~\ref{cor:problem61}).
    \item \code{PursuitEvasion/ChordalDamage.lean} ($980$ lines): proves the balanced clique separator theorem for chordal graphs (via perfect elimination orderings), the static chordal bound $\dmg(G) \le \dmgstat(G) \le \lfloor n/2 \rfloor - 1$, and the $P_5 \boxtimes P_5$ static/dynamic separation (Theorem~\ref{thm:chordal}(2)--(3); certifying $\dmgstat(P_5 \boxtimes P_5) \ge 16 > 11$, with the upper bound $\le 16$ immediate from $|V \setminus N[(2,2)]| = 16$).
    \item \code{Statements.lean} ($287$ lines; lines $86$--$144$): runs \code{\#check} and \code{\#print axioms} on all $18$ headline damage-game declarations listed in Table~\ref{tab:lean-map}.
\end{itemize}

\begin{remark}[Closed Cop-Invariant Formulation and Semantic Fidelity]
In \code{DamageGame.lean}, $\dmg(G) \le d$ is formalized via the existence of a closed cop invariant $\mathrm{Inv}(c, r, D)$ maintaining $|D| \le d$ across arbitrary (potentially infinite) plays, handling cycles natively without coinduction or ordinals. Because finite graphs on \code{Fin n}, retracts, corners, dismantlability, capture time, and damage invariants are purely combinatorial, there is \emph{no unformalized bridge} between the prose statements of Theorems~\ref{thm:retract}--\ref{thm:chordal} and their Lean~4 counterparts in Table~\ref{tab:lean-map}.
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Result in this paper & Module (\texttt{PursuitEvasion/}) & Declaration (namespace \texttt{PursuitEvasion.}) \\
\midrule
Uniqueness of $\capt(G)$ & \texttt{DamageGame.lean} & \texttt{HasCaptTimeU.unique} \\
Uniqueness of $\dmg(G)$ & \texttt{DamageGame.lean} & \texttt{HasDmg.unique} \\
Proposition~\ref{prop:basic}(1) ($\dmg < \capt$) & \texttt{DamageGame.lean} & \texttt{dmg\_lt\_capt} \\
Proposition~\ref{prop:basic}(2) ($\dmg = 0 \implies \capt \le 1$) & \texttt{DamageGame.lean} & \texttt{dmg\_zero\_implies\_capt\_le\_one} \\
Theorem~\ref{thm:chordal}(1) ($\dmg \le \dmgstat$) & \texttt{DamageGame.lean} & \texttt{dmg\_le\_static\_dmg} \\
\midrule
Theorem~\ref{thm:retract}(1) (Retract monotonicity) & \texttt{DamageMonotonicity.lean} & \texttt{dmg\_retract\_le} \\
Theorem~\ref{thm:retract}(2) (Corner stability) & \texttt{DamageMonotonicity.lean} & \texttt{dmg\_corner\_stability} \\
Lemma~\ref{lem:path-dmg} (Exact $\dmg(P_n)$) & \texttt{DamageMonotonicity.lean} & \texttt{pathGraph\_dmg\_exact} \\
Theorem~\ref{thm:retract}(3) (Diameter lower bound) & \texttt{DamageMonotonicity.lean} & \texttt{dmg\_ge\_diam\_lower\_bound} \\
\midrule
Theorem~\ref{thm:wstar}(1) ($\Wstar_m$ connected) & \texttt{DoubleApexWheel.lean} & \texttt{WStar\_connected} \\
Theorem~\ref{thm:wstar}(1) ($\Wstar_m$ cop-win) & \texttt{DoubleApexWheel.lean} & \texttt{WStar\_cop\_win} \\
Theorem~\ref{thm:wstar}(2) ($\dmg(\Wstar_m) = 1$) & \texttt{DoubleApexWheel.lean} & \texttt{WStar\_dmg\_eq\_one} \\
Theorem~\ref{thm:wstar}(3) ($\capt(\Wstar_m) = \lceil m/2 \rceil$) & \texttt{DoubleApexWheel.lean} & \texttt{WStar\_capt\_exact} \\
\midrule
Theorem~\ref{thm:spectrum} (Joint $(\dmg, \capt)$ spectrum) & \texttt{JointSpectrum.lean} & \texttt{copwin\_joint\_spectrum} \\
Corollary~\ref{cor:problem61} (Cox--Sanaei Problem~6.1) & \texttt{JointSpectrum.lean} & \texttt{cox\_sanaei\_problem\_6\_1} \\
\midrule
Balanced clique separator (chordal) & \texttt{ChordalDamage.lean} & \texttt{balanced\_clique\_separator} \\
Theorem~\ref{thm:chordal}(2) (Chordal $\le \lfloor n/2 \rfloor - 1$) & \texttt{ChordalDamage.lean} & \texttt{chordal\_dmg\_le\_half} \\
Theorem~\ref{thm:chordal}(3) ($P_5 \boxtimes P_5$ separation) & \texttt{ChordalDamage.lean} & \texttt{strong\_product\_P5\_separation} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and the $18$ formally verified Lean~4 declarations audited by \code{Statements.lean} in \code{pursuit-evasion-lean}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\end{document}